\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,booktabs,array}
\usepackage[margin=1in]{geometry}
\usepackage{microtype}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Terminal Access in Complementary Spanning Trees with At Most Two Missing Neighbors},pdfauthor={Robert Barritz},pdfsubject={Computer-assisted terminal-access theorem and deficiency-three reduction},pdfkeywords={spanning trees, bispanning graph, subsequence-interchangeable ordering, terminal access, computer-assisted proof}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{remark}
\newcommand{\TA}{\operatorname{TA}}

\title{Terminal Access in Complementary Spanning Trees\\with At Most Two Missing Neighbors}
\author{Robert Barritz}
\date{10 October 2026\quad Manuscript 0.3 (MP05)}
\begin{document}
\maketitle
\begin{abstract}
Let a loopless multigraph be the physically labelled union of two disjoint spanning trees $A$ and $B$. We prove that if some vertex is nonadjacent to at most two other vertices, every physical edge of either tree can occur in the first pair of an ordering for which every contiguous exchange into $B$ is a spanning tree. The mate is freely chosen, and no initial interval-interchangeable ordering is assumed. The arbitrary-rank argument uses rooted reductions, simultaneous path expansion, and two exhaustively qualified finite certificate domains. The larger domain comprises 52 colored kernel models and 8,265 decorated modules; it certifies 44,665,716 target obligations. We also classify the proper tight blocks at deficiency three, solve the resulting infinite corridor family, and reduce the unresolved three-missing-neighbor problem to at most one simple atomic 3-connected core along any chosen decomposition. The three-missing-neighbor theorem and general graphic subsequence-interchangeable base orderability remain open.
\end{abstract}
\paragraph{Assurance and release status.}
This is an AI-assisted, computer-assisted research manuscript prepared under AIM-R v2.4.2 \cite{AIMR}. Its source results have recorded AI proof audits and exact computational replays. A focused external AI audit found no counterexample or identified proof defect in the structural arguments, but did not replay the full deficiency-two bank because the supplied editorial archive omitted it; no qualified human-specialist certification, proof-assistant verification, or novelty clearance is recorded. The written reductions and the finite certificate statements are separate proof dependencies. The supplement distinguishes historical successful replays from present launch refusals and never treats an interrupted check as a pass.

\section{Introduction and statements}
Baumgart introduced subsequence-interchangeable base orderings and proposed their existence for graphic matroids \cite{Baumgart}. A modern formulation uses two ordered bases and requires every contiguous exchange from one into the other to remain a basis \cite{GMOSY}. We work with the corresponding spanning-tree language, keeping the source tree fixed. This prevents an unjustified interchange of the two colors. The terminology agrees with that formulation; our additional requirement concerns an individually prescribed physical edge at an end of the ordering.

Let $G=(V,A\mathbin{\dot\cup}B)$ consist exactly of two disjoint spanning trees, and put $r=|V|-1$. Parallel edges of opposite colors are distinct physical labels. A word
\[
 W=((a_1,b_1),\ldots,(a_r,b_r))
\]
uses every label of $A$ and $B$ once. It is a \emph{source-$B$ SI word} if
\[
 T_I=B-\{b_i:i\in I\}+\{a_i:i\in I\}
\]
is a spanning tree for every nonempty contiguous index interval $I$. The empty selection is $B$. Reversal preserves SI, since it preserves the family of interval selections. We call $f$ \emph{terminal-accessible} if it occurs in the first token of some SI word; reversal equivalently permits the last token. Its mate is not prescribed.

For a vertex $h$ define its \emph{root deficiency} by
\[
 d_h(G)=|V|-1-|N_G(h)|,
\]
where neighbors are distinct vertices. Write $\TA(d)$ for terminal access at every physical edge of every loopless complementary-tree pair having some root of deficiency at most $d$.

\begin{theorem}[Two missing neighbors]\label{ta2}
$\TA(2)$ holds. In particular, if $d_h(G)\le2$, every physical edge of either color is terminal-accessible without an initial SI-word assumption.
\end{theorem}

The finite qualifications used in the proof are positive existence tables. They do not list every SI word or assert connectedness of the SI bank. Their witnesses satisfy all retained expansion constraints in one word.

\begin{theorem}[The deficiency-three frontier]\label{d3main}
Relative to Theorem~\ref{ta2}, $\TA(3)$ is equivalent to terminal access at every physical target of simple atomic 3-connected pairs with a root of exact deficiency three. Along any chosen sequence of the decomposition operations below, at most one descendant remains in that unresolved sector. In the simple 3-connected strongly oriented sector, every proper tight set is a marked $K_4$ with a single outside corridor; this entire infinite non-atomic family has terminal access.
\end{theorem}

Here \emph{atomic} means that no proper vertex set $U$, $2\le |U|<|V|$, induces $2|U|-2$ physical edges. Since both color restrictions are forests, equality is equivalent to both restrictions being spanning trees on $U$. Such a set is \emph{tight}. Three-connectivity means ordinary vertex connectivity, with at least four vertices; it carries no SI-support assumption.

The paper proves terminal access for a structural class, not for every graphic pair. Its immediate inherited-attachment consequence appears in Section~\ref{attachments}. The statement that arbitrary further children retain terminal access is not made.

\section{Physical composition and reduction to atomic cores}
\begin{lemma}[Parallel tokens]\label{parallel}
An opposite-color parallel pair can be contracted and later restored as a whole token at any position of an SI word. Root deficiency cannot increase under that contraction. A restored pair may be first; another first target is preserved by inserting it later.
\end{lemma}
\begin{proof}
Parallel edges in the two trees must have opposite colors, and there cannot be a third parallel edge. Contract their endpoints and delete the pair. Both color classes remain trees and no loop survives. In every mixed selection after restoration, exactly one edge of the pair is present. Contracting it gives the smaller mixed graph, so the original is connected with $|V|-1$ edges exactly when the quotient is a tree. A global interval projects to an interval or the empty set. For deficiency, merging two nonroot vertices removes one vertex and either removes one nonneighbor or merges two neighbors; it cannot increase the number of nonneighbors. Merging the root with another vertex preserves all its old outside neighbors and may add more.
\end{proof}

\begin{lemma}[Tight-factor concatenation]\label{tightconcat}
If $U$ is proper and tight, terminal access in $G[U]$ and $G/U$ implies terminal access in $G$, with every actual external endpoint restored at its original port.
\end{lemma}
\begin{proof}
Put the factor containing the target first, and concatenate its target-first word with an SI word of the other factor. A global interval projects to intervals or empty selections in the two factors. Replace the contracted vertex of the quotient mixed tree by the actual inside mixed tree. Connectivity and edge count give a tree. All physical labels appear once, including the first target.
\end{proof}

After parallel reduction, $G$ is simple. If $h\in U$, both factors rooted at $h$ and at the contracted $U$ vertex have deficiency at most $d_h(G)$. If $h\notin U$, at most one edge of each color joins $h$ to $U$, because the color restriction inside $U$ is a tree. Thus $|U|\le d_h(G)+2$. Every vertex of the simple inside pair has at least two distinct neighbors, so its deficiency is at most $|U|-3\le d_h(G)-1$. Quotient deficiency at $h$ does not increase.

\begin{lemma}[Ordered two-separation bridge]\label{bridge}
Suppose a simple atomic pair has a two-separator with poles $u,v$. Its two smaller complementary-tree factors, obtained by adding opposite-color virtual $uv$ edges, compose terminal access without a common-tail or prescribed-mate premise. Both factors have permitted root deficiency whenever the original does.
\end{lemma}
\begin{proof}
There is no cut vertex: each side plus such a vertex would be tight. A degree-two vertex would also leave a proper tight set after deletion. Hence the minimum degree of a simple atomic pair is at least three. For sides $V_1,V_2$ meeting in $\{u,v\}$, write $n_i=|V_i|$. Atomicity bounds the induced side counts by $2n_i-3$. Since $n_1+n_2=|V|+2$ and the total count is $2|V|-2$, equality holds on both sides and no physical edge $uv$ exists. On each side one color is a tree and the other a pole-separating two-forest; the roles are reversed across sides. Add the virtual edge in the missing color.

These factors are atomic. A proper tight set excluding a pole pair would be tight in $G$. A proper tight set containing both poles, after adjoining the opposite full side and removing its virtual edge, would again give a proper tight set in $G$. Each factor therefore has at least four vertices and minimum degree at least three.

Choose $W_1$ first at the real target and $W_2$ first at its virtual edge. Replace the virtual-containing token of $W_1$ by the token pairing its real mate with the real mate of $W_2$'s first token, in $A,B$ order. Delete the first token of $W_2$. The combined order is
\[
 W_1^{\mathrm{before}},\ \text{bridge},\ W_1^{\mathrm{after}},\ W_2^{\mathrm{tail}}.
\]
Every interval projects to intervals or empty selections, and the virtual-selection flags agree: an interval containing both bridge and some $W_2$ tail contains a prefix of that tail; without the bridge neither virtual token is selected. At either common flag value, one physical side is a tree and the other a pole-separating two-forest. Their union is a tree. The first target survives even if it was the real mate of $W_1$'s virtual edge.

If $h$ is a pole, adding the absent other pole as a virtual neighbor lowers each factor's deficiency to at most $d_h(G)-1$. If $h$ is internal to the near side, every far interior vertex was a nonneighbor of $h$. The near deficiency decreases. The far factor has at most $d_h(G)+2$ vertices and minimum degree three, so any of its roots has deficiency at most $d_h(G)-2$.
\end{proof}

\begin{proposition}[Loopless extension]\label{extension}
For any nonnegative $d$, a terminal-access theorem for simple atomic 3-connected pairs of deficiency at most $d$ extends to all loopless pairs of that deficiency.
\end{proposition}
\begin{proof}
Use strong induction on vertex count. First contract a parallel pair; otherwise split a proper tight set; otherwise use a two-separation or the core premise. The previous deficiency bounds permit every smaller factor. A one-vertex pair has no target. A rank-one pair consists of opposite parallel edges and is restored by Lemma~\ref{parallel}. A simple three-vertex complementary pair cannot exist, because it needs four edges. Every reduction strictly decreases vertex count, so no circular same-size premise is used.
\end{proof}

\section{Rooted closure and simultaneous expansion}
Root both color trees toward $h$. At a spoked vertex there is one outgoing nonspoke parent; at a missing vertex there are two, of opposite colors. In a simple 3-connected pair call a degree-three spoked vertex $v$ \emph{eligible} if its incoming nonspoke $uv$ and outgoing nonspoke $vq$ have different colors and $u$ is spoked. If $uv,vh$ have color $c$, then $vq,uh$ have the opposite color. Set
\[
 F_v=\{uv,vh,vq,uh\}.
\]

\begin{lemma}[Rooted closure]\label{closure}
For positive deficiency $d$, if $\TA(d-1)$ holds, every physical target outside $F_v$ is terminal-accessible. Every physical label belongs to at most two such sets. With three eligible vertices all targets are accessible. If two eligible vertices have a common forbidden target, they are consecutive color changes on the same coherently directed path and their intersection is exactly $\{vw,hv\}$, where the intervening run is the single edge $vw$.
\end{lemma}
\begin{proof}
Smooth $uv,vh$ to a color-$c$ edge $uh$, and delete the opposite-color leaf $vq$. The new edge and the old spoke $uh$ are opposite-color parallels. Contract them, then repeatedly contract any vertex whose two rooted parents now lie in the contracted root set $C$. Each step is an actual parallel-pair contraction.

If no old missing vertex joined $C$ or gained an edge into it, $C-h$ would be nonempty and contain only old spoked vertices. Any edge from an outside spoked vertex into $C-h$ points toward $C$: both parents of a vertex already in $C$ are in $C$. That outside vertex also has its root spoke, so closure would absorb it. No missing vertex has an edge into $C$ by the supposition. Consequently $C-h$ is a proper union of components of $G-\{h,v\}$, contrary to three-connectivity. Thus the quotient has deficiency at most $d-1$.

Apply $\TA(d-1)$, restore later parallel pairs as whole tokens, and restore the special pair last. Reverse, perform the boundary lift of Lemma~\ref{boundary} at its new first target, and reverse back. A target outside the four changed labels remains first. The boundary lemma is elementary and independent of the terminal theorem, so this reference is not an induction premise.

A nonspoke belongs to a forbidden set only at an endpoint. A spoke $hy$ belongs to $F_y$ and possibly to the set at $y$'s unique outgoing successor. Hence no label is forbidden three times. A shared nonspoke forces adjacent eligible endpoints; a shared spoke forces one to be the other's predecessor. Such degree-two nonspoke vertices lie on the same coherent path. Its single intervening edge gives the stated intersection. Otherwise the intersection is empty.
\end{proof}

\begin{lemma}[Endpoint-spoke expansion]\label{expansion}
Suppose an SI token pairs $uv$ with an opposite-color spoke $uh$, where $u,v,h$ are distinct. Replace $uv$ by a same-color path $x_0=u,x_1,\ldots,x_k=v$, keep $s_0=uh$, and add opposite-color spokes $s_i=x_ih$ for $1\le i<k$. Replace the old token by the consecutive block pairing $x_ix_{i+1}$ with $s_i$. Any order within that block is valid. Separate slots satisfying these pairings in one SI word may all be expanded, and a prescribed label in a first block may be put first.
\end{lemma}
\begin{proof}
For any clone selection, exactly one of path edge and spoke at each $x_i$ is present. If every path edge is present, the local graph is the old edge $uv$ subdivided. Otherwise follow the path from $u$ to its first absent edge: its spoke provides the old connection $uh$. Every other new component attaches once at $h$ or $v$. Replacing this local forest by the indicated old connection preserves the tree property for an arbitrary surrounding graph.

For an $A$ path the old token is selected exactly when \emph{all} clones are selected. For a $B$ path it is selected exactly when \emph{any} clone is selected. In a new interval all interior clone blocks are fully selected, and only the two end blocks can be partial. The all/any rules therefore project it to an old interval or the empty set. Apply the local forest reduction and the old SI property.

Choosing the other endpoint spoke only reverses physical path indexing. Disjoint slot resources give separate tokens, so successive expansions retain every later slot and preserve SI. An unchanged first token stays first; in an expanded first block any desired clone can be first. The old endpoint spoke is clone zero. This proves arbitrary length and simultaneous expansion, without combining different witnesses for different slots.
\end{proof}

\section{The deficiency-zero and deficiency-one bases}
For a simple 3-connected pair with $N=|V|-1$ nonroot vertices and deficiency $d$, deleting $h$ gives a 2-connected graph $R$ with $N+d$ edges. At $d=0$ it is a cycle, so $G$ is a wheel. At $d=1$ it is a theta: the degree excess is two, and a single degree-four vertex would be a cut vertex. The unique missing vertex $x$ is one theta branch; call the other $w$. Rooted directions give paths $D:w\to x$ and $S,F:x\to w$. At $x$ the two outgoing paths have opposite first colors. All other spokes are opposite to the outgoing path color.

\begin{lemma}[Physical wheel access]\label{wheel}
Every complementary pair on a wheel has terminal access at every physical edge, with fixed source $B$.
\end{lemma}
\begin{proof}
Index the rim edges $r_i=i(i+1)$ modulo $k\ge3$ and spokes $s_i=ih$. A monochromatic rim run has exactly one same-color endpoint spoke: zero disconnects that color and two create a cycle. These choices propagate, giving two coherent spoke phases. Reflection permits the phase in which $s_i$ is opposite $r_i$, without swapping colors.

For any common root, pair its two color-parent edges at each owner. A selected owner set realizes a directed cycle $C$ exactly if it includes every owner $P_C$ where $C$ uses $A$ and excludes every owner $N_C$ where it uses $B$. The resulting functional digraph is a tree iff no such cycle occurs. Thus an owner order is SI exactly when the order hull of every $P_C$ contains an owner of $N_C$.

At hub $h$ the only cycle is the rim. Let $P=\{i:r_i\in A\}$ and $N=\{i:r_i\in B\}$. Both are nonempty. If both have size at least two, any prescribed first owner admits a negative owner between positive owners. If $|P|\ge2$ and $|N|=1$, only that lone negative owner is excluded.

If $P=\{0\}$, root at $k-1$. The tokens at owners $0,h,i$ are respectively $(r_0,r_{k-1})$, $(s_{k-1},s_0)$, and $(s_i,r_i)$ for $1\le i\le k-2$. The cycle signs are $P_C=\{0,j\}$ and $N_C=\{h,1,\ldots,j-1\}$. Orders $0,h,(1,\ldots,k-2)_{\mathrm{perm}}$ and their reversals satisfy every hull condition. Rooting instead at $0$ gives tokens $h:(s_1,s_0)$, $1:(r_0,r_1)$, $i:(s_i,r_i)$ for $2\le i\le k-1$. Cycle signs are $\{h,j\}$ and $\{1,\ldots,j-1\}$; orders $h,1,(2,\ldots,k-1)_{\mathrm{perm}}$ and reversals cover the remaining labels.

If $N=\{0\}$, the hub covers all owners but zero. Root at $1$, with tokens $h:(s_0,s_1)$, $0:(r_{k-1},r_0)$, $j:(r_{j-1},s_j)$ for $2\le j\le k-1$. The cycle signs are $P_C=\{h,0,k-1,\ldots,j+1\}$ and $N_C=\{j\}$. Order $h,(2,\ldots,k-1)_{\mathrm{perm}},0$ and its reversal satisfy the hull conditions and access the two missing labels. This treats both sparse color cases separately.
\end{proof}

Proposition~\ref{extension} now proves $\TA(0)$. At deficiency one, Lemma~\ref{closure} with this premise handles all targets outside the hard intersection. On $D$ there is no ineligible change; on $S,F$ a change is ineligible only immediately after $x$, with first run length one. With at most two eligible changes there are at most seven monochromatic runs in total. Two eligible changes sharing a hard target are consecutive with a unit separating run. Shorten every longer run to three edges, retaining first and last physical edges and designating the middle edge as a slot.

\begin{lemma}[Finite theta qualification]\label{thetafinite}
Consider all simple complementary theta-spoke graphs just described, with $S$ starting in $A$, $F$ in $B$, $D$ in either color, run lengths $1,2,3$, at most three runs on $D$, four on each of $S,F$, and seven in total. Retain graphs with at most two eligible changes and nonempty hard target intersection $H$, taking $H$ to be all labels when none is eligible. Every target in $H$ has an SI word first at that target satisfying all middle-edge/endpoint-spoke slots simultaneously.
\end{lemma}
\begin{proof}[Computer-assisted finite proof]
The complete ordered-path-string domain contains 2,922 presentations and 9,816 target obligations, with maximum rank 14. The retained bank is independently regenerated from binary path strings, including exact graph, target, and slot identities. A literal tree checker verifies all 407,348 nonempty witness intervals and every simultaneous slot constraint. The supplement includes the complete bank and both domain and physical-expansion checks. No isomorphism quotient or source-color swap is used. The certificate statement is the finite existence premise, not a conclusion inferred from graph counts.
\end{proof}

The hard-rank bounds for zero, one, and two eligible changes are respectively 10,13,14: the longest theta path totals are 11,14,15, and rank is total theta length minus one. All eligible vertices and predecessors survive the collars. With some eligible vertex, hard labels survive physically. With none, an erased target is represented by a slot whose first clone can be chosen at that target. Lemma~\ref{expansion} expands all slots in the same qualified word. This proves the simple 3-connected core result at deficiency one, and Proposition~\ref{extension} proves $\TA(1)$.

\section{The two-missing-neighbor kernel and hard grammar}
Assume now simple atomic 3-connected $G$ with $d_h(G)=2$. Write $R=G-h$ and $N=|V(R)|$. Then
\[
 |E(R)|=N+2,\qquad \sum_{v\in R}(\deg_R(v)-2)=4.
\]
Missing vertices have degree at least three in $R$. Suppress degree-two paths. A loop would imply a cut vertex in $R$. With $b$ branch vertices the loopless kernel has $b+2$ paths, and $2\le b\le4$. The possibilities are: four parallel paths; a triangle with multiplicities $2,2,1$; $K_4$; and a four-cycle with opposite sides doubled. For $b=3$ the degree equations force the multiplicities. For $b=4$, a loopless cubic multigraph without parallel pairs is $K_4$; a doubled pair forces the opposite doubled pair and joining edges. A triple pair would disconnect it.

Every internal spoked path vertex has one incoming and one outgoing nonspoke, so each kernel path is coherently directed. Missing branches have two outgoing parents of opposite colors; spoked branches have one, opposite their spoke. Atomicity forces strong nonspoke orientation: a proper sink component together with $h$ would be closed under both color-parent maps and hence tight. After color-preserving relabeling, the domain contains 52 colored models, distributed as $1,14,37$ at $b=2,3,4$.

At a path color change the incoming edge equals the spoke color. Its predecessor is missing exactly for a possible initial ineligible change immediately after a missing tail. There are at most four such changes, one on each outgoing missing arc, and each initial run then has length one. Every later change is eligible.

Lemma~\ref{closure}, using $\TA(1)$, reduces the target problem to the following grammar. With zero eligible changes qualify all labels. With one, qualify its four labels $F_v$. With two, only a nonempty intersection matters; both changes then lie on one active path with a unit run between them, and two labels remain. Three eligible changes already settle every target.

Shorten every monochromatic run longer than three to three edges while retaining its first and last physical edges. Runs of one or two edges are unchanged. Missing incidences, change vertices, predecessors, and every forbidden physical label remain. A three-edge run has a middle-edge slot with its two opposite-color internal endpoint spokes as candidate mates. Different slots have disjoint candidate spoke resources.

The shortened graph stays simple and 3-connected. No long path becomes direct and no new parallel edge is created. If $h$ survives two deletions, every surviving spoked vertex still reaches it. A separate component must consist only of missing vertices. Minimum degree three excludes a missing singleton; the missing pair can separate exactly when it is adjacent and has at most two distinct external spoked neighbors. The collars retain precisely these missing incidences and neighbor identities. If $h$ is deleted, $R$ minus one vertex remains connected.

For these strong simple C3 deficiency-two models atomicity follows as well. A root-containing tight set is excluded by parent closure. A root-free tight set contains at most one spoked vertex of each color, hence at most four vertices. Simplicity forces it to be $K_4$. It would consume all four units of $R$ degree excess, leaving no boundary edge. Then $R=K_4$ and $h$ has degree two, contradicting three-connectivity.

\begin{lemma}[Hard core rank bound]\label{rankbound}
With smaller-deficiency terminal access available, the unresolved collar cores at deficiency $d>0$ have ranks at most $10d$, $10d+3$, and $10d+4$ for zero, one, and two eligible changes with nonempty hard intersection. At $d=2$ the respective bounds are $20,23,24$.
\end{lemma}
\begin{proof}
Degree excess gives at most $2d$ branch vertices and at most $k\le3d$ paths. There are at most $q\le2d$ initial ineligible changes. With $t$ eligible changes there are $k+q+t$ runs. The $q$ initial exception runs are unit runs, as is the additional separating run when $t=2$ has a hard intersection. Thus the nonspoke count $L$ satisfies
\[
 L\le3(k+q+t)-2q-2\mathbf1_{t=2}.
\]
Rank equals $L-d$, so substitution gives the bounds. The last bound is for the hard-intersection grammar, not every two-change decoration. No sharpness claim at every $d$ is made.
\end{proof}

\section{Complete finite qualification and proof of TA(2)}
The kernel domain is regenerated in two different ways: edge-multiset/orientation enumeration, and independent destination choices for the two differently colored outgoing parents at missing branches and the single outgoing parent elsewhere. Both check connectivity and color constraints, then compare exact canonical tuples without color interchange. This gives the same 52 models. The mathematical kernel classification in the preceding section supplies the arbitrary-rank coverage argument.

For each model choose optional initial exceptions on its four outgoing missing arcs. For $t=1,2$ mark an active path. Apart from fixed initial unit runs and the $t=2$ separating unit run, each run has length choice $1,2,3$. If an active path leaves a missing branch without an initial exception, its first run has choices $2,3$, so the first eligible predecessor is genuinely spoked. Retain exactly the two-tree realizations, and apply the simple C3 filter stated above. Every path edge has a distinct integer physical ID; spokes follow in owner order. The hub is the final vertex.

\begin{lemma}[Finite deficiency-two qualification]\label{finite2}
Every required target of every main core in this grammar has a source-$B$ SI word whose first token contains that target and whose matching satisfies every retained middle-edge/endpoint-spoke slot simultaneously.
\end{lemma}
\begin{proof}[Computer-assisted finite proof]
The independent reference generator regenerates and compares the complete model and module sets, including the plain-text input consumed by the physical bank checker. The complete domain and qualification totals are in Table~\ref{counts}. These are physical presentations, deliberately including symmetric duplicates, rather than graph-isomorphism classes.

Each module file stores the main/nonmain flag of every lexicographic mixed-radix length tuple and positive words for every main tuple. The checker reconstructs the graph, slot triples, eligible forbidden sets, and target IDs from the domain. It requires exact tuple order and count, exact filter flags, a color-respecting bijection in each word, all simultaneous slot pairings, every literal interval tree, and complete target coverage by first or last tokens. Reversal turns a last-target certificate into a first-target certificate. Missing, truncated, duplicate, or extra records are rejected; theorem replays permit zero gaps.

The sealed complete replay checks 23,285,662 stored words and 2,589,147,334 literal interval obligations. Discovery pruning, retry order, and discovery failures are not premises: only supplied positive words and their independent physical checks are used. The full certificate bank is included in this paper's review package, not replaced by aggregate hashes or a small control subset.
\end{proof}

\paragraph{Proof-to-certificate interface.}
The supplement's finite-proof guide maps each colored model to its
decorated module IDs, the lexicographic run-length domain and the
corresponding binary certificate file. It also identifies the exact
main filters, physical target sets and simultaneous slot requirements
reconstructed by the checker. Its machine-readable crosswalk covers
all 52 models and all 8,265 modules. Domain generation, positive-word
validation and the arbitrary-rank expansion remain separate steps;
the crosswalk introduces no additional existence premise.

\begin{table}[htbp]\centering\small
\begin{tabular}{rrrrr}\toprule
Eligible & Modules & Raw presentations & Main presentations & Targets\\\midrule
0 & 561 & 335,097 & 323,868 & 7,877,100\\
1 & 3,852 & 6,278,634 & 6,131,436 & 24,525,744\\
2, hard & 3,852 & 6,278,634 & 6,131,436 & 12,262,872\\\midrule
Total & 8,265 & 12,892,365 & 12,586,740 & 44,665,716\\\bottomrule
\end{tabular}
\caption{The complete deficiency-two finite qualification. Main means simple C3 complementary physical input. All required targets are covered.}\label{counts}
\end{table}

\begin{proof}[Proof of Theorem~\ref{ta2}]
The lower bases $\TA(0)$ and $\TA(1)$ have been established separately. Given a simple atomic C3 deficiency-two input and target, rooted closure either accesses it directly or leaves one of the complete hard patterns. Normalize its colored directed kernel and shorten its runs with actual collars retained. Lemma~\ref{finite2} gives one target-first word satisfying every slot. Pull its labels back to the retained physical core and expand every slot by Lemma~\ref{expansion}.

If the target survives outside a first expanded block it stays first. If it is an endpoint spoke of that block, put its physical clone first. In the zero-eligible case, a target erased inside a run is accessed by first choosing its core slot as terminal target, then making the desired physical clone first. With an eligible vertex, all hard labels survive the collars. Thus every physical target is covered at arbitrary length. Proposition~\ref{extension} gives the loopless theorem. Its vertex-count induction uses the just-proved core premise, while rooted closure uses only the previously proved smaller-deficiency premise.
\end{proof}

\section{Inherited attachments}\label{attachments}
Splitting a physical color-$c$ edge $uv$ means replacing it by $uz,zv$ of color $c$ and adding an opposite-color cap $zw$, where $w$ is any old vertex, including an endpoint. The new labels remain distinct even if parallel edges result.

\begin{lemma}[Fixed-source boundary lift]\label{boundary}
A terminal SI word at either-colored physical target admits an inherited adjacent SI lift for every old attachment vertex $w$.
\end{lemma}
\begin{proof}
Let the first token be $(a,b)$. Its singleton makes $B-b+a$ a tree. Hence both $a$ and $b$ cross the two shores of $B-b$. For the target $e\in\{a,b\}$ retain endpoint $x$ opposite the shore containing $w$, and let $y$ be the other endpoint.

For $e=a$, replace the old first token by $(xz,b)$ and insert $(zy,zw)$ immediately after it. Intervals containing both new tokens are old interval trees with $a$ subdivided; those containing neither have the new cap as a leaf. Those containing only the second token have $zy$ as a leaf on an old interval omitting the first. The only remaining interval is the first-token singleton, namely $B-b+xz+zw$, which joins the two shores through $z$.

For $e=b$, insert $(zw,zy)$ before the retained token $(a,xz)$. Both selected gives an old first-containing tree with cap leaf; neither selected gives an old tree with $b$ subdivided. Only the retained second token selected gives an old first-containing tree with $zy$ leaf. The remaining new-token singleton is again $B-b+xz+zw$. All are trees by the same shore choice. The argument explicitly treats the source-color asymmetry.
\end{proof}

\begin{corollary}\label{kclass}
Every pair in Theorem~\ref{ta2} has an inherited adjacent lift for every physical split target and every old cap vertex. Its ordinary source-$B$ SI bank is nonempty whenever it has a physical target.
\end{corollary}
No bound on how many further attachment children stay in the deficiency-two class follows from this corollary. It is not a proof of unrestricted attachment coverage or graphic SIBO.

\section{The exact deficiency-three residual sector}
Let $G$ be simple with root deficiency three and $R=G-h$ 2-connected. Let $M$ be the three missing vertices. Then
\[
 |E(R)|=|V(R)|+3,\qquad \sum_{v\in R}(\deg_R(v)-2)=6.
\]
Atomicity again gives strong nonspoke orientation.

\begin{lemma}[Missing-cluster cuts]\label{clustercut}
Assume minimum degree of $G$ is at least three and $R$ is 2-connected. Then $G$ is 3-connected iff every nonempty connected $K\subseteq M$ has at least three distinct external neighbors in $R$.
\end{lemma}
\begin{proof}
Deleting $h$ and one other vertex leaves $R$ connected. If $h$ survives, any component outside its component consists only of surviving missing vertices; its external neighbors would all have been among the at most two deleted vertices. Conversely, deleting a missing cluster's at most two external neighbors separates it from $h$, and root degree at least three leaves a root neighbor surviving. A disconnected missing subset with small boundary has a connected component with no larger boundary, so it is enough to check connected subsets. For three missing vertices this includes the entire triple when connected, not only singleton and pair tests.
\end{proof}

\begin{theorem}[Marked tight block and corridor]\label{corridor}
In the simple C3 exact-deficiency-three class with strong nonspoke orientation, every proper tight set is a $K_4$ on $M\cup\{z\}$ for a single spoked vertex $z$. If it exists, $R$ is exactly this $K_4$ and one outside path joining two distinct missing vertices, with at least two internal spoked vertices. The marked $K_4$ is unique, and the entire family is terminal-positive.
\end{theorem}
\begin{proof}
A proper tight set containing $h$ is closed under both parent maps and contradicts strong orientation. A tight set $U$ excluding $h$ contains at most one spoked vertex of each color, since two same-color spokes and the induced color tree would make a cycle. Thus $|U|\le5$.

If there are two spoked vertices, their spokes have opposite colors and consume the unique outgoing parent edge of each color from $U$. All nonspoke parents remain inside $U$, making it a sink set. It is proper in $R$: C3 gives $|V(R)|\ge6$, while $|U|\le5$. Strong connectivity excludes this. Hence at most one vertex of $U$ is spoked. Simplicity excludes tight sets of size two or three. Therefore $U=M\cup\{z\}$ is $K_4$.

Its four vertices contribute four units of degree excess plus one for every edge leaving $U$. Two-connectivity supplies at least two boundary edges through distinct attachments. The total excess six forces exactly two boundary edges and degree two at every outside vertex. Connectivity then makes the outside a single path. If an attachment is $z$, deleting $z$ and the other attachment leaves remaining missing vertices isolated, contradicting C3. Both attachments are distinct missing vertices. The root's neighbors are $z$ and the path interiors, so at least two interiors are necessary. Outside degree-two vertices cannot form another $K_4$, proving uniqueness. Conversely, this construction with at least two interior vertices passes Lemma~\ref{clustercut}.

The tight inside factor is a complementary $K_4$. Its quotient is a wheel with dominating root $h$: the corridor closes through the contracted vertex, which retains the physical spoke $hz$. Both factors have $\TA(2)$. Lemma~\ref{tightconcat}, with the target factor first and actual ports restored, gives every physical target at every corridor length.
\end{proof}

\begin{proposition}[Collar preservation]\label{d3collar}
Three-edge collar shortening preserves simplicity, C3, strong nonspoke orientation, and atomicity of an exact-deficiency-three main input. It preserves every actual missing-cluster neighbor identity and every hard-target and slot resource.
\end{proposition}
\begin{proof}
Only internal spoked degree-two nonspoke vertices of a monochromatic run are suppressed. Both color trees are preserved by same-color suppression and opposite-color leaf-spoke deletion. Every edge incident with $M$ is a retained first or last collar edge with its actual neighbor unchanged. New middle edges have two internal spoked endpoints and cannot duplicate an old off-path edge. The suppressed kernel and its directed reachability are unchanged.

All missing-cluster boundaries are identical before and after shortening. Root degree remains at least three: a connected component of the missing-induced graph has at least three external neighbors, all spoked, and their actual incidences survive. Lemma~\ref{clustercut} therefore preserves C3. Any new tight set would, by Theorem~\ref{corridor}, be a marked $K_4$. It cannot use a new middle edge, whose endpoints are both spoked, so its six edges already existed physically before shortening. Thus atomicity is preserved. Changes, predecessors, and their forbidden labels retain their collar incidences. Separate slots still require one word satisfying all their mates; preservation of the domain asserts no such existence theorem.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{d3main}]
Consider a chosen decomposition of any loopless pair of deficiency at most three. Parallel contractions leave one quotient. Once its deficiency drops below three, Theorem~\ref{ta2} closes it.

For a proper tight set $U$ excluding $h$, simplicity gives $4\le|U|\le5$. At most two vertices are spoked, so at least two missing vertices lie in $U$, and at least one spoke enters $U$. Every root of the inside factor has deficiency at most $|U|-3\le2$; contracting $U$ removes at least two nonneighbors and introduces a neighbor, leaving quotient deficiency at most one. Both factors are settled by $\TA(2)$.

If $h\in U$, put $i=|M\cap U|$. Inside deficiency is $i$, and quotient deficiency is at most $3-i$. When $i=1,2$ both factors are settled; when $i=0$ only the quotient can remain unresolved; when $i=3$ only the inside can. Therefore at most one branch continues.

In an atomic two-separation, if $h$ is a pole both factors have deficiency at most two. If internal to the near side, the far interior size $k$ satisfies $2\le k\le3$, because far factors have at least four vertices. Near deficiency is $3-k\le1$; any root in the far factor has deficiency at most $(k+2)-1-3=k-2\le1$. Both factors are settled. Lemma~\ref{bridge} retains targets literally.

Every continuing factor has fewer vertices. The unresolved branch therefore ends either at $\TA(2)$ or at one simple atomic C3 exact-deficiency-three core. If every physical target of that core is terminal-accessible, restore the off-branch factors with Lemmas~\ref{parallel} and \ref{tightconcat}, using the target factor first. A target removed with a parallel pair has its whole restored token first. This reconstructs access for every original target. Conversely those cores belong to the loopless deficiency-three class. The equivalence is established. Uniqueness is within the chosen decomposition, not a canonical-core theorem independent of choices.
\end{proof}

\paragraph{A literal corridor control.}
On vertices $0,\ldots,6$ with $h=6$, take
\[
 A=\{02,12,13,36,04,45\},\qquad
 B=\{01,03,23,15,46,56\}.
\]
These are paths. The missing vertices are $0,1,2$, $R$ is $K_4$ on $0,1,2,3$ plus corridor $0-4-5-1$, and there are zero eligible vertices. It is simple C3 and strongly oriented but non-atomic. Thus the automatic-atomicity conclusion for deficiency two cannot be transferred to deficiency three. Theorem~\ref{corridor} still accesses every target.

\paragraph{The remaining finite premise.}
Degree excess bounds the exact-$d=3$ kernel by six branches and nine paths. Rooted closure using $\TA(2)$ again leaves zero, one, or two eligible changes with nonempty hard intersection. With the same initial-exception and collar grammar the respective ranks are at most $30,33,34$. A finite residual inventory has 2,793 colored kernels, with branch-count distribution $9,212,1100,1472$ at $b=3,4,5,6$. Its 2,587,990 symbolic modules represent 92,130,977,718 length presentations \emph{before} the main filters. These are inventory counts, not checked terminal graphs.

To prove the joint-slot compiler premise, every required physical target in every main core must have \emph{one} full SI word satisfying \emph{all} retained endpoint-spoke slots. This finite qualification, denoted FQ3 in the working records, is unproved. Separate slot witnesses do not suffice. Failure of a slot-constrained grammar would not be a counterexample to unrestricted terminal access. Neither $\TA(3)$ nor general graphic SIBO is concluded here.

\section{Certificates, provenance, and review}
The review supplement contains the manuscript source, this complete reading edition, the original mathematical proof sources, both finite domains, their positive certificates, portable verification entry points, historical receipts, and a claim/dependency ledger. The full deficiency-two bank has 8,265 binary module files using magic \texttt{N6B1}, little-endian module and tuple counts, main flags, and byte-valued physical edge IDs. Rank at most 24 keeps IDs below 48. The checker reconstructs rather than trusts the graph, target and slot data.

The complete historical native replay on 3 October 2026 covers all 83 disjoint shards and exactly the totals in Table~\ref{counts}. Its verifier is a literal disjoint-set forest implementation; the Windows port replaces the documented GNU intrinsics and selects binary output before writing bytes. Python domain, structure, control, expansion and lower-deficiency stages have paired normal and optimized reports. The independent domain generators differ in enumeration structure; the physical checker differs from the discovery rank oracle. The native portability copy is \emph{not} a second independently designed native verifier.

The manuscript-preparation complete replay verified all 8,265 certificate modules and reproduced the totals in Table~\ref{counts}. The paired Python domain, structure, control and expansion checks agreed in normal and optimized modes. Separate deficiency-three checks validate the inventory and controls, not FQ3. The supplement retains the software requirements, execution receipts and complete attempt history; the present evidence-interface revision changes no mathematical source or certificate. The initial focused external AI audit corroborated the structural arguments and small physical cases but lacked the main bank. A follow-up external AI audit on 10 October 2026 completed the full replay of all 8,265 modules and all target obligations in Table~\ref{counts}, with zero gaps, and all six paired Python stages. A separately written adjacency-based checker corroborated a stratified sample spanning all 52 models; it was not an independently designed complete-bank replay. Exact review artifacts and completed scopes are retained in the supplement. The written arbitrary-rank reductions remain AI-reviewed research arguments without recorded human-specialist assessment or proof-assistant certification.

The required reviewer tasks are to audit the physical composition and closure arguments, the ALL/ANY expansion rules, the two finite-domain coverage reductions, and the deficiency-three single-branch bookkeeping; then replay the certificates. No discovery search is needed to validate the finite existence lemmas. A hash match establishes byte identity, not theorem correctness. Literature screening and specialist review remain separate release gates. No universal novelty or priority claim is made.

\paragraph{AI contribution and correction access.}
The proofs, software, manuscript preparation and AI audits were developed with substantial assistance from OpenAI Codex/ChatGPT and Anthropic Claude, under the author's direction. AIM-R v2.4.2 specifies the assurance distinctions used here. Human responsibility for release rests with the author. Corrections may be submitted through \url{https://tally.so/r/XxVr7O}; name and reply address are optional. No personal email address is included in the public-facing manuscript.

\end{document}